\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage{qgc}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\usepackage{qgc-notation}
\hypersetup{
  pdftitle={Near-Zone Viscous Dissipation Is Paid by the Source, Not by the Gravitational Wave},
  pdfsubject={The power dissipated in viscous matter inside the near zone of a source of gravitational waves is supplied by the source and is not removed from the wave},
  pdfkeywords={gravitational waves, viscosity, near zone, tidal heating, radiation reaction, core-collapse supernovae, neutron-star mergers}
}
\newcommand{\lbar}{{\mkern0.75mu\mathchar'26\mkern-9.75mu\lambda}}
\newcommand{\Pdiss}{P_{\mathrm{diss}}}
\newcommand{\Pinf}{P_{\infty}}
\newcommand{\freg}{f_{\mathrm{reg}}}
\newcommand{\phiS}{\phi_{S}}
\newcommand{\phiR}{\phi_{R}}
\title{Near-Zone Viscous Dissipation Is Paid by the Source,\\Not by the Gravitational Wave}
\author{\qgcauthor}
\date{December 10, 2026}

\begin{document}
\maketitle
\begin{abstract}
Bishop and co-authors have computed the viscous dissipation in a shell of matter around a source of
gravitational waves: at radii $r$ small against $c/\omega$ it exceeds Hawking's wave-zone rate by a
factor $f_E$ that grows as $315/x^8$, $x=\omega r/c$. Equating the dissipated power with a loss
of wave energy, they conclude that the waves of core-collapse supernovae and merger remnants are damped
significantly, in some cases almost completely. We show that the dissipation formula is right, its
leading term being Newtonian tidal heating of freely falling matter, and that the second step does not
follow. For a prescribed source and a weak, spherically symmetric, local, purely dissipative absorber,
the power reaching infinity changes by minus twice the dissipation the absorber would suffer in the
regular, source-free part of the source's field; the rest is extra work done by the source. For a
quadrupole and a thin shell of viscous dust this change is $-2\freg/f_E$ times the dissipated power,
with $\freg$ in closed form: $-4x^{10}/1575$ for $x\ll1$, and $-1$ on average in the wave zone, where
Hawking's attenuation is recovered. Solved at all orders in the viscosity in the Newtonian near zone,
with self-gravity, the model gives a bounded dissipation and a radiated power $|1+\kappa|^2$ times the
bare one, $\kappa$ being the exterior response coefficient of the shell: within the published parameter
ranges, between $0.55$ and $1.15$, against optical depths of up to $10^{10}$ from the published formula.
The low end is the gravitational screening of an inviscid shell of density $\rho_0$ with $4\pi G\rho_0/\omega^2\approx2$,
present without viscosity, where neither model is reliable; the viscous part is at most $0.31$
(supernova, $100$~Hz) and $0.17$ (mergers). Within this model the dissipated power is drawn from the
source; there is no optical depth. A driven source radiates $|1+\kappa|^2$ times its bare power; a
freely oscillating source rings down faster, and how much signal is lost then depends on the source.
\end{abstract}
\section{Introduction}

A gravitational wave that crosses viscous matter far from its source loses little: Hawking's
rate~\cite{Hawking1966} (see also Refs.~\cite{Weinberg1971,Madore1973}) removes the fraction $16\pi G\eta\,\Delta r/c^3$ of its energy in a layer of
thickness $\Delta r$ and shear viscosity $\eta$. Bishop, van der Walt and Naidoo~\cite{Bishop2022}
extended the calculation to matter close to the source. For a thin spherical shell of radius $r$ around
a quadrupole source of angular frequency $\omega$ they find that the power dissipated in the shell is
Hawking's value multiplied by
\begin{equation}
  f_E(x)=1+\frac{2}{x^2}+\frac{9}{x^4}+\frac{45}{x^6}+\frac{315}{x^8},\qquad x=\frac{\omega r}{c}=\frac{r}{\lbar},
  \label{eq:fE}
\end{equation}
their Eq.~(14), where $\lbar=c/\omega$ is the reduced wavelength. They then write: ``Conservation of
energy implies that the energy being absorbed by the viscous fluid must be balanced by a reduction in
the GW energy'', and obtain a damping law, their Eqs.~(15)--(17), in which the quantity we shall call
$\tau_E=16\pi G\eta\,\Delta r f_E/c^3$, integrated over the shell, acts as an optical depth. Their
abstract concludes that ``in most cases there will be significant damping, and in some cases that it is
almost complete''. Later papers~\cite{Kakkat2023,Bishop2024a,Bishop2024b,Bishop2025,Beckering2026},
reviewed in Ref.~\cite{Kakkat2026}, apply the law to core-collapse supernovae, merger remnants and
matter around merging black holes. The matter is found to be strongly
heated~\cite{Kakkat2023,Bishop2024a}, and for supernovae, where the formula gives $\tau_E$ of $10^{8}$
to $10^{10}$ at $100$~Hz, Ref.~\cite{Bishop2025} states: ``In all models, the GW damping was almost complete. This
implies that the GW signal from a CCSNe, even if nearby, would not be observable except possibly in a
frequency band greater than 1kHz.'' The authors attach caveats: the numbers of Ref.~\cite{Bishop2022}
``should not be regarded as precise statements, but rather as estimates'' (its Sec.~4), those of
Ref.~\cite{Bishop2024a} ``should not be interpreted as quantitative predictions, but rather as
qualitative'', such waves ``cannot properly be treated as small perturbations''~\cite{Bishop2025}, and
the matter is a test shell~\cite{Beckering2026}. Our subject is not the precision of the estimates but
the step from dissipation to attenuation.

The dissipation formula is right: we recover Eq.~\eqref{eq:fE} from the tidal field of the source acting
on matter in free fall, and its leading near-zone term is Newtonian tidal heating. But conservation of
energy requires only that the dissipated power be supplied, and close to a source there are two
suppliers: the outgoing wave, and the source itself, working against the field that the disturbed matter
sends back to it. The papers examined hold the amplitude of the source fixed and do not solve the field
equations with the viscous stress as a source, so the division is not computed there.

A small antenna near a lossy object shows what to expect. The object sits in the near field, far
stronger than the radiation field and tied to the source. The currents induced in it dissipate
energy and their field acts back on the antenna, so that the generator supplies the dissipated power
directly~\cite{Wheeler1959,Karlsson2004,Mirmoosa2020}. The object casts no shadow: the energy it takes
was never in the outgoing wave. The decay of an excited molecule near a
metal~\cite{Chance1978,Ruppin1982}, tidal heating in binaries~\cite{BildstenCutler1992} and absorption
by a black-hole horizon~\cite{PoissonSasaki1995} are booked in this way. What an absorber
takes from the wave, to first order, is what it absorbs from the regular part of the source's field,
half the retarded minus half the advanced field, through which the source feels its own
radiation~\cite{Dirac1938,WheelerFeynman1945}; this is a form of the optical theorem for a source at
finite distance~\cite{Athanasiadis2002,Carney2004}. The physics is known. We add the compact first-order balance (Sec.~\ref{sec:identity}; we have not found its third
relation or the near-zone power $x^{4l+2}$ written out), its closed form for the gravitational
quadrupole and viscous dust (Sec.~\ref{sec:gravity}), and the solution of the same model at all orders
in the viscosity (Sec.~\ref{sec:allorders}).

\paragraph{What is not shown.} The model is a point quadrupole of prescribed amplitude, cold dust, a
constant viscosity at the wave frequency and linear response. (a)~The static weight of the dust is
balanced by a fixed body force. This removes the tidal restoring force of the central mass $M$, an
idealization shared with Ref.~\cite{Bishop2022}, although $GM/r_1^3\omega^2$, with $r_1$ the inner
radius, is $470$ for $1.4$ solar masses inside $10$~km at $100$~Hz and $1.3$ to $8.7$ for the cases at
$1$ and $2$~kHz. (b)~The closed forms are for a flat background, while the compactness $GM/rc^2$ is
$0.21$ to $0.38$. References~\cite{Bishop2024b} and~\cite{Bishop2025} use a Schwarzschild and a static
matter background, and the latter finds a dissipation $2$ to $8$ times that of its flat-background
calculation. We argue in Sec.~\ref{sec:identity} that the first-order balance holds on any static
background; our numbers are then indicative only.
(c)~Section~\ref{sec:gravity} and Appendix~\ref{app:reciprocity} are of zeroth order in the density
$\rho_0$ of the shell, although $\varepsilon=4\pi G\rho_0/\omega^2$ is $2.1$ for the supernova shell at
$100$~Hz. (d)~The all-orders solution is Newtonian, although some cases have $\omega r/c\ge0.5$ at the
outer radius; for $\tau_E\gg1$ at $x\approx1$ we have no controlled statement. (e)~The gravitational
form of the balance rests on an energy and reciprocity argument (Appendix~\ref{app:reciprocity}) and a
direct calculation for a thin spherical shell; it is not proved in general. Pressure and realistic
sources are not treated: nothing here predicts how much signal a real supernova or remnant loses to
viscosity. Equations~\eqref{eq:freg}, \eqref{eq:result}, \eqref{eq:k0} and~\eqref{eq:first} are
closed forms; the all-orders values are numerical. Fields vary as $e^{-i\omega t}$, powers are averages
over a period, and $L$ is the power radiated by the source in the absence of matter.

\section{The energy balance for a linear field}
\label{sec:identity}

Let a field $\phi$ obey a linear equation with a prescribed source $J$ of frequency $\omega$, for a
scalar wave $(\nabla^2+\omega^2/c^2)\phi=-J$, and let $\phi=\mathsf{G}J$ be the retarded solution in
empty space. Write $\langle u,v\rangle=\int u^*v\,d^3x$, with the field normalized so that a source $j$
does the work $(\omega/2)\,\mathrm{Im}\langle j,u\rangle$ per unit time on a field $u$. Propagation in
empty space is reciprocal and lossless: the kernel of $\mathsf{G}$ is symmetric in its two points and
the advanced kernel is its complex conjugate. Split
\begin{equation}
  \mathsf{G}=\mathsf{G}_S+i\,\mathsf{G}_R,\qquad
  \phi=\phiS+i\,\phiR,\qquad \phiS=\mathsf{G}_SJ,\quad\phiR=\mathsf{G}_RJ ,
  \label{eq:split}
\end{equation}
with $\mathsf{G}_S$ and $\mathsf{G}_R$ real and symmetric; for the scalar wave their kernels are
$\cos(\omega R/c)/4\pi R$ and $\sin(\omega R/c)/4\pi R$ at distance $R$.
The time-symmetric field $\phiS$ is bound to the source and carries no net energy outward. The field
$\phiR$ is source-free and regular, and only it does work on the source:
$L=(\omega/2)\langle J,\mathsf{G}_RJ\rangle$. The absorber responds linearly, with an induced source
$\delta J=\mathsf{K}u$ in a field $u$. We take the response weak and purely dissipative,
$\mathsf{K}=i\mathsf{A}$ with $\mathsf{A}$ Hermitian and non-negative. The power dissipated by a field
$u$ is the work done on the induced source, $D[u]=D(u,u)$ with
$D(u,v)=(\omega/2)\langle u,\mathsf{A}v\rangle$.

\begin{proposition}\label{prop:identity}
To first order in $\mathsf{A}$ and at fixed $J$, the dissipated power $\Pdiss$, the change $\delta W$ of
the work done by the source per unit time and the change $\delta\Pinf$ of the power reaching infinity
are
\begin{equation}
  \Pdiss=D[\phiS]+D[\phiR]-X,\qquad
  \delta W=D[\phiS]-D[\phiR],\qquad
  \delta\Pinf=-2D[\phiR]+X,
  \label{eq:identity}
\end{equation}
with the interference term $X=2\,\mathrm{Im}\,D(\phiS,\phiR)$.
\end{proposition}

\begin{proof}
$\Pdiss=D[\phiS+i\phiR]$; expanding the Hermitian form gives the first relation. The absorber adds the
field $\delta\phi=\mathsf{G}\mathsf{K}\phi$, on which the source does the work
$\delta W=(\omega/2)\,\mathrm{Im}\langle J,\mathsf{G}\mathsf{K}\phi\rangle$. Since the kernel of
$\mathsf{G}$ is symmetric, $\langle J,\mathsf{G}v\rangle=\langle\mathsf{G}^*J,v\rangle$, and
$\mathsf{G}^*J=\phiS-i\phiR$ is the advanced field. Hence
$\delta W=(\omega/2)\,\mathrm{Re}\langle\phiS-i\phiR,\mathsf{A}(\phiS+i\phiR)\rangle$; the cross terms
are $i$ times a real number and drop out, which gives the second relation. In the steady state
$\delta W=\Pdiss+\delta\Pinf$, which gives the third.
\end{proof}

The first two relations differ in one sign, and that is the content. What the absorber takes from the bound field $\phiS$ the source supplies. What it takes from the
regular field is missing at infinity twice over: it is absorbed, and the source, relieved of part of its
radiation reaction, does less work.

$X$ vanishes if the source has a common phase and the absorber is reciprocal ($\mathsf{A}$ real and
symmetric), or if the absorber is spherically symmetric, local or at least reciprocal, and lies outside
a compact source, since each multipole of $\phiS$ and $\phiR$ then has a real radial function and
different multipoles do not mix. It does not vanish for a common phase with a complex Hermitian $\mathsf{A}$, or for a
rotation-invariant radial kernel that is not reciprocal. A reactive
part of the response, $\mathsf{K}=\mathsf{K}_h+i\mathsf{A}$ with $\mathsf{K}_h$ Hermitian, dissipates
nothing and adds $\omega\,\mathrm{Re}\langle\phiS,\mathsf{K}_h\phiR\rangle$ to both $\delta W$ and
$\delta\Pinf$: a change of the radiating moment, not absorption (Sec.~\ref{sec:allorders}).

The proof uses that the kernel is symmetric and that its conjugate is the advanced kernel, not that
space is flat. Both hold for the frequency-domain kernel on any static background, so the Proposition is
expected to hold there, with $\phiS$ and $\phiR$ from the real and imaginary parts of
that kernel. This is an argument; we have made no calculation on a curved background.

\paragraph{The scalar thin shell.} For the scalar field, a compact source of multipole order $l$ and a
thin shell of radius $r$ with local isotropic absorption, the radial functions of $\phiR$ and $\phiS$
at the shell are the spherical Bessel functions $j_l(x)$ and $y_l(x)$, $x=\omega r/c$, so that $X=0$ and
\begin{equation}
  \frac{\delta\Pinf}{\Pdiss}=-\frac{2\,j_l^2(x)}{j_l^2(x)+y_l^2(x)} .
  \label{eq:scalar}
\end{equation}
In the wave zone the ratio oscillates about a mean of $-1$: on average the dissipated power is taken
from the wave. In the near zone it is $-2x^{10}/2025$ for $l=2$ and of order $x^{4l+2}$
in general. This shell can also be solved at any strength. Let $\beta$ be its dimensionless absorption strength,
$\mathsf{A}=(\beta c/\omega r^2)\,\delta(r'-r)$, so that $\Pdiss/L=\beta\,(j_l^2+y_l^2)$ at first order.
The field outside the shell is the bare field divided by $1+\beta j_lh_l$, with $h_l=j_l+iy_l$, hence
\begin{equation}
  \frac{\Pinf}{L}=\frac{1}{|1+\beta\,j_l(x)\,h_l(x)|^2},\qquad
  \frac{\Pdiss}{L}=\frac{\beta\,(j_l^2+y_l^2)}{|1+\beta\,j_lh_l|^2},
  \label{eq:scalar-exact}
\end{equation}
whose term linear in $\beta$ is Eq.~\eqref{eq:scalar}. The term of second order exceeds the linear one
once $\Pdiss>2L$, and for strong absorption $\Pinf\to0$: at $x=0.05$, $l=2$ and $\beta=1$ the
first-order dissipation is $5.8\times10^{8}L$, the exact one $3.4\times10^{7}L$, and $\Pinf=0.059\,L$.
A strongly absorbing scalar shell silences its source, by an induced moment that cancels the source's.
That the wave survives strong dissipation is therefore not a consequence of
Proposition~\ref{prop:identity}; for gravity it follows from a property of matter
(Sec.~\ref{sec:allorders}).

\section{Gravity: the quadrupole and a thin shell of viscous dust}
\label{sec:gravity}

We evaluate the two dissipations of Proposition~\ref{prop:identity} for the case of
Ref.~\cite{Bishop2022}: a point mass quadrupole on a flat background and a thin spherical shell of cold
matter of thickness $\Delta r$ and shear viscosity $\eta$ at radius $r$, whose elements move freely in
the field of the source. The mass of the shell is neglected (zeroth order in its density).

\paragraph{Free-fall shear.} Matter in free fall is sheared by the tidal field $E_{ij}=c^2R_{0i0j}$,
which is invariant under gauge transformations of the linearized field. Neighbouring elements separated
by $\xi_j$ accelerate relative to each other by $-E_{ij}\xi_j$, so matter with no other motion has the
pure shear $\sigma_{ij}=-iE_{ij}/\omega$, $E_{ij}$ being symmetric and trace-free in vacuum. The
viscous stress is $-2\eta\sigma_{ij}$, and
\begin{equation}
  \Pdiss=\eta\int\sigma_{ij}\sigma_{ij}^*\,d^3x=\frac{\eta}{\omega^2}\int E_{ij}E_{ij}^*\,d^3x .
  \label{eq:heating}
\end{equation}
The magnetic part of the tidal field does not shear matter at rest at this order. Outside the source the
field of an electric quadrupole is built from one radial function $\psi(x)$: $e^{ix}/x$ for the retarded
field, $\sin x/x$ for its regular part, $\cos x/x$ for its time-symmetric part. The integral of
$E_{ij}E_{ij}^*$ over the sphere is a quadratic form in $\psi$ and $\psi'=d\psi/dx$,
\begin{equation}
  f[\psi]=\Big(x^2-2+\frac{35}{x^2}\Big)|\psi|^2
  +2\Big(2x-\frac{13}{x}+\frac{105}{x^3}\Big)\mathrm{Re}\,(\psi^*\psi')
  +\Big(8-\frac{60}{x^2}+\frac{315}{x^4}\Big)|\psi'|^2 ,
  \label{eq:fpsi}
\end{equation}
the same for a linearly oscillating, a rotating and a general quadrupole, and normalized so that the
dissipation in the field with radial function $\psi$ is $16\pi(G\eta\,\Delta r/c^3)\,L\,f[\psi]$.

\paragraph{The retarded field.} With $\psi=e^{ix}/x$, Eq.~\eqref{eq:fpsi} gives
$\Pdiss/L=16\pi(G\eta\,\Delta r/c^3)f_E(x)$ with $f_E$ of Eq.~\eqref{eq:fE}, term by term: the result of
Ref.~\cite{Bishop2022}. In the wave zone it is Hawking's rate. In the near zone it is
$5040\pi\,(G\eta\,\Delta r/c^3)(\lbar/r)^{8}$, and a Newtonian calculation of the tidal shear of free
matter around a quadrupole gives the same coefficient, $5040\pi=16\pi\times315$: the near-zone
dissipation of Ref.~\cite{Bishop2022} is tidal heating.

\paragraph{The regular field.} With $\psi=\sin x/x$,
\begin{equation}
  \freg=\tfrac12f_E-\tfrac12p\cos2x+q\sin2x ,\quad
  p=1-\frac{14}{x^2}+\frac{129}{x^4}-\frac{585}{x^6}+\frac{315}{x^8},\quad
  q=\frac{2}{x}-\frac{21}{x^3}+\frac{165}{x^5}-\frac{315}{x^7}.
  \label{eq:freg}
\end{equation}
The inverse powers cancel at small $x$: $\freg=2x^2/5-2x^4/15+\dots$ for $x\ll1$, and
$\freg\to\sin^2x$ for $x\gg1$. The time-symmetric part, $\psi=\cos x/x$, gives $f_E-\freg$, so $X=0$, as it must be for a spherical
shell.

\paragraph{Result.} By Proposition~\ref{prop:identity}, extended to the gravitational field in
Appendix~\ref{app:reciprocity}, and with values in Table~\ref{tab:ratio},
\begin{equation}
  \frac{\delta\Pinf}{L}=-\frac{32\pi G\eta\,\Delta r}{c^3}\,\freg(x),\qquad
  \frac{\delta\Pinf}{\Pdiss}=-\frac{2\freg}{f_E}\longrightarrow
  \begin{cases}-4x^{10}/1575,&x\ll1,\\[2pt]-(1-\cos2x),&x\gg1.\end{cases}
  \label{eq:result}
\end{equation}
In the wave zone the ratio averages to $-1$: a thick shell far from the source
attenuates the wave at Hawking's rate. In the near zone the power taken from
the wave falls as $x^2$ while the dissipation rises as $x^{-8}$: the wave loses only what the regular
field dissipates, and near the source that field is the uniform radiation-reaction tidal field
$(2G/5c^5)\,d^5I_{ij}/dt^5$ of Burke and Thorne~\cite{MTW1973}, $I_{ij}$ being the trace-free quadrupole moment of
the source. A direct calculation of the wave radiated by the
viscous stress $-2\eta\sigma_{ij}$ and of its interference with the wave of the source reproduces the
first of Eqs.~\eqref{eq:result} at $x=0.5$, $1$, $2$ and $5$, for linearly oscillating, rotating and
general quadrupoles.

\begin{table}[t]
\centering
\footnotesize
\begin{tabular}{rccc}
\toprule
$x=\omega r/c$ & $f_E$ & $\freg$ & $\delta\Pinf/\Pdiss$ \\
\midrule
$0.1$ & $3.155\times10^{10}$ & $3.987\times10^{-3}$ & $-2.53\times10^{-13}$ \\
$0.5$ & $8.367\times10^{4}$ & $9.198\times10^{-2}$ & $-2.20\times10^{-6}$ \\
$1$ & $372$ & $0.2854$ & $-1.53\times10^{-3}$ \\
$2$ & $3.996$ & $0.4208$ & $-0.211$ \\
$5$ & $1.098$ & $0.6521$ & $-1.19$ \\
\bottomrule
\end{tabular}
\caption{Thin shell of viscous dust around a quadrupole source: dissipation factors of the retarded
field and of its regular part, and their ratio $-2\freg/f_E$. Closed forms, Eqs.~\eqref{eq:fE}
and~\eqref{eq:freg}.}
\label{tab:ratio}
\end{table}

\paragraph{The shells of the applications.} The share of the dissipated power that comes out of the
wave is $2\freg/f_E$, and for a shell of finite thickness twice the ratio of the integrals of $\freg$ and
$f_E$ over the shell. For the shells of Sec.~\ref{sec:allorders} it ranges from $2.5\times10^{-18}$
(supernova shell, $10$ to $30$~km, at $100$~Hz) to $9\times10^{-7}$ (merger shell, $10$ to $12$~km, at
$2$~kHz), and is $3.3\times10^{-5}$ for a shell from $12$ to $24$~km at $2$~kHz. The remainder is extra work done by the source.

\section{All orders in the viscosity}
\label{sec:allorders}

The published optical depths are far above one, where a first-order statement decides nothing: at second
order the viscous force rearranges the matter, as in the scalar shell, and the mass of the shell changes
the radiating quadrupole reactively. In the near zone the problem is Newtonian and linear, and we solve
it at any viscosity and density.

\paragraph{Model.} The source is a point quadrupole with potential
$\Phi_s=a\,r^{-3}Y_{2m}e^{-i\omega t}$, $Y_{2m}$ orthonormal on the sphere. The shell occupies
$r_1<r<r_2$ with $\omega r_2/c\ll1$. It is cold dust of uniform density $\rho_0$ with constant shear
viscosity $\eta$ and no bulk viscosity; its static weight is balanced by a fixed body force and its
faces are free of viscous traction. The velocity $v_i$, the density perturbation $\delta\rho$ and the
induced potential $\Phi_{\mathrm{ind}}$ obey
\begin{equation}
  \rho_0\,\partial_tv_i=-\rho_0\,\partial_i(\Phi_s+\Phi_{\mathrm{ind}})+2\eta\,\partial_j\sigma_{ij},\qquad
  \partial_t\delta\rho+\rho_0\,\partial_iv_i=0,\qquad
  \nabla^2\Phi_{\mathrm{ind}}=4\pi G\,\delta\rho ,
  \label{eq:model}
\end{equation}
with $\sigma_{ij}$ the trace-free symmetric part of $\partial_jv_i$ and the displaced faces included in
$\delta\rho$. The induced potential is $b\,r^2Y_{2m}$ in the cavity and $a_{\mathrm{ind}}r^{-3}Y_{2m}$
outside the shell. There are two response coefficients: the interior one, $b$, and the exterior one,
$\kappa=a_{\mathrm{ind}}/a$, which measures how the shell screens or enhances the quadrupole of a source
inside it. It is not the tidal Love number, the response to a distant perturber. The
parameters are $\varepsilon=4\pi G\rho_0/\omega^2$, $N=\eta/\rho_0\omega r_2^2$ and $s=r_1/r_2$. ``Test
dust'' means that $\Phi_{\mathrm{ind}}$ is dropped from the equation of motion, the limit
$\varepsilon\to0$ of Sec.~\ref{sec:gravity}. The radial modes are known in closed form; the boundary
conditions leave a linear system that we solve numerically.

\paragraph{The two responses.} The source does work on the matter through the potential the matter
produces at the source, the interior potential. Its extra work per unit time is
\begin{equation}
  P_{\mathrm{src}}=\frac{5\omega}{8\pi G}\,\mathrm{Im}\,(a^*b)
  \;=\;\Pdiss=\eta\int\sigma_{ij}\sigma_{ij}^*\,d^3x .
  \label{eq:Psrc}
\end{equation}
The second equality is Newtonian energy conservation with conservative internal forces, and the
numerical solutions satisfy it in every case. The dissipated power is supplied by the source, at any
viscosity. The wave is radiated by the total quadrupole, $1+\kappa$ times the bare one:
$\Pinf/L=|1+\kappa|^2(1+\chi_{\mathrm{rr}})$, where $\chi_{\mathrm{rr}}$, the absorption of the radiation-reaction field, reduces at first order to
Eq.~\eqref{eq:result} integrated over the shell and reaches about $2\times10^{-3}$ in magnitude in the
cases computed. The exterior response decides what the wave does, the interior one what the source pays.

\paragraph{Closed forms.} Without viscosity, test dust has $\kappa=0$ exactly and
$b/a=-(3\varepsilon/5)(r_1^{-5}-r_2^{-5})$, real: the shell absorbs no work and does not change the
wave. With self-gravity,
\begin{equation}
  \kappa_0=-\frac{6\varepsilon^2(1-s^5)}{25\,(1+\varepsilon)+6\varepsilon^2(1-s^5)} ,
  \label{eq:k0}
\end{equation}
real and between $-1$ and $0$: a heavy inviscid shell screens the source and reduces the radiated power
without absorbing anything. At first order in the viscosity, for test dust
($\varepsilon\to0$),
\begin{equation}
  \frac{\Pdiss}{L}=720\pi\,\frac{G\eta}{c^3}\,\lbar^{8}\big(r_1^{-7}-r_2^{-7}\big),
  \label{eq:first}
\end{equation}
which for a thin shell is the near-zone term of Sec.~\ref{sec:gravity}. Self-gravity reduces this first-order dissipation, by
the factor $0.19$ for the supernova shell at $100$~Hz ($\varepsilon=2.1$, $s=1/3$), $0.79$ at
$\varepsilon=0.21$ and $0.975$ at $\varepsilon=0.021$ (numerical). For test dust $\kappa$ has no term
linear in $\eta$, so the radiated power is unchanged at this order; with sharp faces its first term is
of order $\eta^{3/2}$ and comes from the viscous boundary layers at the faces.

\paragraph{The dissipation is bounded.} Equation~\eqref{eq:first} grows linearly with $\eta$ only while
the viscous force is a small perturbation of free fall. Once the viscous penetration depth
$d_\eta=(2\eta/\rho_0\omega)^{1/2}$ is comparable with the size of the shell the matter resists the
shear, and in this Stokes limit $\Pdiss\propto1/\eta$. The dissipation therefore has a maximum.
Numerically, for thick shells of test dust ($\varepsilon\to0$),
\begin{equation}
  \max_\eta\frac{\Pdiss}{L}=\mathcal{C}_s\,\varepsilon\Big(\frac{\lbar}{r_1}\Big)^{5},\qquad
  \mathcal{C}_{1/3}=1.7029,\qquad \mathcal{C}_{1/2}=1.5344,
  \label{eq:max}
\end{equation}
reached at $\eta/\rho_0\omega r_1^2\approx0.04$ to $0.055$, where $d_\eta\approx0.3\,r_1$; with
self-gravity at $\varepsilon=2.12$ the coefficient for $s=1/3$ falls from $1.70$ to $0.75$. For test dust
$\mathrm{Re}\,\kappa/\varepsilon$ lies between $-0.017$ and $+0.37$ over all viscosities, and $|\kappa|$
does not exceed $0.39$ in the cases computed. This is where gravity with dust differs from the scalar
shell of Sec.~\ref{sec:identity}, whose induced moment can cancel that of the source. Mass is positive
and there is no gravitational conductor: the induced exterior quadrupole stays of order $\varepsilon$
or smaller in every case computed, and the Stokes limit caps the dissipation. The wave survives because the
response of the matter is bounded, not because of Proposition~\ref{prop:identity}.

\begin{table}[t]
\centering
\footnotesize
\begin{tabular}{lcccccc}
\toprule
Shell, frequency & $\eta$ & $\varepsilon$ & $\kappa$ & $\Pdiss/L$ & $|1+\kappa|^2-1$ & $\tau_E$ \\
\midrule
$10$--$30$ km, $100$ Hz & $10^{23}$ & $2.12$ & $-0.256+0.00656\,i$ & $2.47\times10^{7}$ & $-0.446$ & $1.5\times10^{8}$ \\
 & $10^{25}$ & $2.12$ & $-0.0939+0.196\,i$ & $3.93\times10^{8}$ & $-0.141$ & $1.5\times10^{10}$ \\
$10$--$30$ km, $1$ kHz$^\dagger$ & $10^{23}$ & $0.0212$ & $(-1.06+0.00725\,i)\times10^{-4}$ & $1.37$ & $-2.11\times10^{-4}$ & $1.52$ \\
 & $10^{25}$ & $0.0212$ & $(-1.09+0.981\,i)\times10^{-4}$ & $63.0$ & $-2.18\times10^{-4}$ & $152$ \\
$10$--$12$ km, $1$ kHz & $10^{24}$ & $0.212$ & $-0.00531+0.0000377\,i$ & $7.69$ & $-0.0106$ & $10.9$ \\
 & $10^{30}$ & $0.212$ & $0.000746-0.00519\,i$ & $90.9$ & $0.00152$ & $1.09\times10^{7}$ \\
$12$--$24$ km, $1$ kHz$^\dagger$ & $10^{24}$ & $0.212$ & $-0.00858+0.0000353\,i$ & $3.11$ & $-0.0171$ & $4.22$ \\
 & $10^{28}$ & $0.212$ & $0.062+0.0263\,i$ & $72.8$ & $0.128$ & $4.22\times10^{4}$ \\
 & $10^{30}$ & $0.212$ & $0.000189-0.00367\,i$ & $6.41$ & $3.92\times10^{-4}$ & $4.22\times10^{6}$ \\
\bottomrule
\end{tabular}
\caption{The shell at all orders in the viscosity, with self-gravity, at viscosities $\eta$
(kg\,m$^{-1}$s$^{-1}$) within the published ranges. Supernova shell (first four rows):
$\rho_0=10^{15}$~kg\,m$^{-3}$. Merger shells (last five): $\rho_0=10^{16}$~kg\,m$^{-3}$. $\tau_E$: optical depth that the first-order formula with $f_E$ assigns to the shell. $^\dagger$~$\omega r_2/c\ge0.5$: the near-zone
assumption is marginal. Numerical. The supernova shell is at the lower end of the published ranges
(Ref.~\cite{Bishop2022}: inner radius $10$ to $30$~km, $\rho\approx10^{15}$~kg\,m$^{-3}$;
Ref.~\cite{Bishop2025}: $10$~km to $30$--$50$~km, $(1$--$5)\times10^{15}$~kg\,m$^{-3}$), viscosities
$10^{23}$ to $10^{25}$; the merger viscosities are $10^{24}$ to $10^{30}$. The shell from $10$ to
$12$~km has the geometry of Ref.~\cite{Bishop2025}, whose density there is about
$4\times10^{16}$~kg\,m$^{-3}$, so that $\varepsilon\approx0.85$ and not $0.21$ at $1$~kHz; the shell
from $12$ to $24$~km is an illustrative thick shell with the density of the thin shell at $12$~km of
Ref.~\cite{Bishop2024a}.}
\label{tab:cases}
\end{table}

\paragraph{The cases of the applications.} Table~\ref{tab:cases} gives the solution for shells modelled
on the published ones. Within the published viscosities $|1+\kappa|^2$ lies between $0.553$ and $0.859$ for the supernova shell
at $100$~Hz, within $2.2\times10^{-4}$ of one for the same shell at $1$~kHz, and between $0.983$ and
$1.149$ for the merger shells. The low end, $0.55$, is the screening $\kappa_0$ of the inviscid shell at
$\varepsilon=2.1$: it is present at $\eta=0$, is not absorption, and belongs to a shell so heavy that
neither a test shell nor a fixed body force describes it. Viscosity moves $|1+\kappa|^2$ by at most
$0.31$ (supernova shell, $100$~Hz) and $0.17$ (merger shells). Beyond the published range the factor
rises to about $1.9$ for the supernova shell at $100$~Hz near $\eta=3\times10^{26}$, and departs from
one by up to about $1.4\times10^{-2}$ at $1$~kHz near $\eta=10^{27}$. The factor $e^{-\tau_E}$ does not
occur. The first-order formula overstates the dissipation of the model: in the first row by about $1.25$
from viscous saturation and about $5$ from self-gravity, at $\eta=10^{25}$ by $38$, of which $22$ is
saturation and $1.7$ self-gravity, and for the shell from $12$ to $24$~km at $\eta=10^{30}$ by more than $6\times10^{5}$.

\paragraph{Damping of the source.} A source driven at fixed amplitude radiates $|1+\kappa|^2L$, and its driver pays
$\Pdiss$ in addition. A source that oscillates freely loses its energy faster by the factor
$1+\Pdiss/L$: its ringdown is shorter, its line broader, and only the fraction $1/(1+\Pdiss/L)$ of its
energy goes into waves. With $\Pdiss/L$ of $2.5\times10^{7}$ to $4\times10^{8}$, as for the supernova shell at
$100$~Hz, that loss of signal is as complete as the one claimed. What differs is the mechanism, damping of the source and not absorption in
transit, and with it what the loss depends on: the energy and the restoring forces of the source, which
dust around a prescribed quadrupole does not describe. A transit filter
$e^{-\tau_E}$ would cut off steeply towards low frequency whatever the source does; a loaded source has
broader lines instead.

\paragraph{The energy budget.} Taken at face value, and with the source paying, the published numbers
give a dissipated energy $\tau_E$ times the wave energy, $1.5\times10^{8}\times10^{39}$~J
$=1.5\times10^{47}$~J for the supernova model at $100$~Hz ($10^{39}$~J is the top of the range of
Ref.~\cite{Bishop2025}), and a heat per unit mass of $6.03\times10^{20}$~K $\times$
$6$~J\,kg$^{-1}$K$^{-1}$ $=3.6\times10^{21}$~J\,kg$^{-1}$, or $4\times10^{4}c^2$ (the largest temperature
rise of its Table~II times its specific heat). In the all-orders model the supernova shell at $100$~Hz
dissipates $2.5\times10^{46}$ to $4.0\times10^{47}$~J for $10^{39}$~J radiated, against roughly
$3\times10^{46}$~J for a whole supernova, and the merger shells at most $8.6\times10^{47}$~J for the
$2.6\times10^{45}$~J radiated that Ref.~\cite{Bishop2024a} assumes ($\Pdiss/L\le331$, reached for $10$ to $12$~km at $1$~kHz near
$\eta=1.4\times10^{29}$). Free fall, a constant viscosity at the wave frequency and a prescribed amplitude
cannot all hold.

\section{Discussion}
\label{sec:discussion}

\paragraph{What is right in the papers examined.} The shear of freely falling matter around a
quadrupole source and the dissipation that follows, Eq.~\eqref{eq:fE}, are computed correctly, and the
$(\lbar/r)^8$ growth is real: viscous matter in free fall near a source is heated by the tidal field far
more strongly than by the wave. The authors' earlier paper on
a dust shell~\cite{Bishop2020} attributes the change of the wave amplitude near the source to a modified
self-force and not to a transfer of energy to the matter, as we do here.

\paragraph{What follows for observability.} That the waves of supernovae or merger remnants are
absorbed on their way out does not follow from the dissipation formula. Nor is the signal suppressed
whichever pays: for a driven source it is not, and for a free mode it is, within the model, but that is
a statement about the source, which the model cannot carry. First, at the
published parameters the source would have to supply more than its energy budget. Second, the matter is bound to the central mass. The
tidal flow of free dust is divergence-free, so pressure does not resist it directly; gravity and
buoyancy do, at frequencies of the order of $(GM/r^3)^{1/2}$, and $GM/r_1^3$ is $470\,\omega^2$ at
$100$~Hz and $1.3$ to $9\,\omega^2$ at $1$ to $2$~kHz. Well below these frequencies the matter follows
the equilibrium tide and its shear is reduced, in order of magnitude by $\omega^2r^3/GM$,
$1/470$ at $100$~Hz, where the published effect is largest; near them $\kappa$ can be of order one with
either sign. Third, the matter in question is also what radiates, so there is no prescribed source
inside a passive shell. The curved-background calculations~\cite{Bishop2024b,Bishop2025} find larger
dissipation; if the balance of Sec.~\ref{sec:identity} holds there, as argued, they change $\Pdiss$ and
not who supplies it. The conclusion that supernova signals are unobservable below $1$~kHz is thus
unsupported in either reading. The energy argument of Sec.~\ref{sec:allorders} does not use the dust
assumption; the magnitudes do. Our all-orders numbers are indicative: the papers examined keep the
matter in free fall at any viscosity.

\paragraph{What a full treatment needs.} How much signal viscosity removes is a property of a model of
the source with viscosity, as in simulations of merger remnants with viscous
hydrodynamics~\cite{ShibataKiuchi2017}, where the signal decays sooner because viscosity changes the
remnant. In the wave zone the damping of waves by matter is small except at frequencies near the Hubble
rate~\cite{BaymPatilPethick2017}, and the wave-zone rate has been applied to matter around coalescing
binaries~\cite{KocsisLoeb2008} and bounded for gravitationally bound systems~\cite{Loeb2020}; the near-zone enhancement concerns the bound field and
not the wave.

\appendix
\section{The energy and reciprocity argument for gravity}
\label{app:reciprocity}

We indicate how the assumptions of Proposition~\ref{prop:identity} hold for the linearized
gravitational field on a flat background with viscous dust as the absorber, at first order in the
viscosity, zeroth order in its density and for averages over a period at one frequency. This is an
argument, not a proof in general. The work done per unit time by a stress-energy
distribution $T^{\mu\nu}$ on a metric perturbation $h_{\mu\nu}$ of the same frequency is proportional to
$\omega\,\mathrm{Im}\int T^{\mu\nu*}h_{\mu\nu}\,d^3x$, which is gauge invariant for a localized conserved
source. In harmonic gauge each component of the trace-reversed perturbation is the scalar retarded
potential of the corresponding component of $T^{\mu\nu}$, so the kernel and its split are those of
Sec.~\ref{sec:identity}. The viscous stress $-2\eta\sigma_{ij}$ alone is not conserved: its divergence is
a force on the dust, which responds with a momentum density and a density change of first order in the
viscosity and independent of the density of the dust. Together they form a conserved source, linear in
the field: the induced source $\mathsf{K}\phi$. The power the field delivers to it is the viscous
heating, Eq.~\eqref{eq:heating}, and the wave it radiates is fixed by its spatial stress alone, which is
why the direct calculation of Sec.~\ref{sec:gravity} needs only $-2\eta\sigma_{ij}$.



\begingroup\footnotesize
\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}

\bibitem{Hawking1966}
S.~W.~Hawking,
\textit{Perturbations of an expanding universe},
Astrophys.\ J.\ \textbf{145}, 544 (1966).
\href{https://doi.org/10.1086/148793}{doi:10.1086/148793}

\bibitem{Weinberg1971}
S.~Weinberg,
\textit{Entropy generation and the survival of protogalaxies in an expanding universe},
Astrophys.\ J.\ \textbf{168}, 175 (1971).
\href{https://doi.org/10.1086/151073}{doi:10.1086/151073}

\bibitem{Madore1973}
J.~Madore,
\textit{The absorption of gravitational radiation by a dissipative fluid},
Commun.\ Math.\ Phys.\ \textbf{30}, 335 (1973).
\href{https://doi.org/10.1007/BF01645508}{doi:10.1007/BF01645508}

\bibitem{Bishop2022}
N.~T.~Bishop, P.~J.~van der Walt, and M.~Naidoo,
\textit{Effect of a viscous fluid shell on the propagation of gravitational waves},
Phys.\ Rev.\ D \textbf{106}, 084018 (2022).
\href{https://doi.org/10.1103/PhysRevD.106.084018}{doi:10.1103/PhysRevD.106.084018}

\bibitem{Kakkat2023}
V.~Kakkat, N.~T.~Bishop, and A.~S.~Kubeka,
\textit{Gravitational wave heating},
Phys.\ Rev.\ D \textbf{109}, 024013 (2024).
\href{https://doi.org/10.1103/PhysRevD.109.024013}{doi:10.1103/PhysRevD.109.024013}

\bibitem{Bishop2024a}
N.~T.~Bishop, V.~Kakkat, A.~S.~Kubeka, M.~Naidoo, and P.~J.~van der Walt,
\textit{Astrophysical and cosmological scenarios for gravitational wave heating},
Phys.\ Rev.\ D \textbf{110}, 084003 (2024).
\href{https://doi.org/10.1103/PhysRevD.110.084003}{doi:10.1103/PhysRevD.110.084003}

\bibitem{Bishop2024b}
N.~T.~Bishop,
\textit{Interaction between gravitational waves and a viscous fluid shell on a Schwarzschild background},
Phys.\ Rev.\ D \textbf{110}, 104062 (2024).
\href{https://doi.org/10.1103/PhysRevD.110.104062}{doi:10.1103/PhysRevD.110.104062}

\bibitem{Bishop2025}
N.~T.~Bishop, V.~Kakkat, and M.~Naidoo,
\textit{Gravitational wave interactions with a viscous fluid: Core collapse supernova, binary neutron star merger, and accretion around a black hole merger},
Phys.\ Rev.\ D \textbf{113}, 064047 (2026).
\href{https://doi.org/10.1103/yndb-ysvp}{doi:10.1103/yndb-ysvp}

\bibitem{Beckering2026}
U.~K.~Beckering Vinckers and N.~T.~Bishop,
\textit{Gravitational wave interactions with matter: Beyond quadrupolar perturbations},
Phys.\ Rev.\ D \textbf{114}, 084080 (2026).
\href{https://doi.org/10.1103/32p5-845t}{doi:10.1103/32p5-845t}

\bibitem{Kakkat2026}
V.~Kakkat, U.~K.~Beckering Vinckers, N.~T.~Bishop, A.~S.~Kubeka, M.~Naidoo, U.~Thattarampilly, and P.~J.~van der Walt,
\textit{Gravitational wave propagation through viscous matter},
arXiv:2605.14956 (2026).
\href{https://arxiv.org/abs/2605.14956}{arXiv:2605.14956}

\bibitem{Wheeler1959}
H.~A.~Wheeler,
\textit{The radiansphere around a small antenna},
Proc.\ IRE \textbf{47}, 1325 (1959).
\href{https://doi.org/10.1109/JRPROC.1959.287198}{doi:10.1109/JRPROC.1959.287198}

\bibitem{Karlsson2004}
A.~Karlsson,
\textit{Physical limitations of antennas in a lossy medium},
IEEE Trans.\ Antennas Propag.\ \textbf{52}, 2027 (2004).
\href{https://doi.org/10.1109/TAP.2004.832335}{doi:10.1109/TAP.2004.832335}

\bibitem{Mirmoosa2020}
M.~S.~Mirmoosa, S.~Nordebo, and S.~A.~Tretyakov,
\textit{Physical meaning of the dipole radiation resistance in lossless and lossy media: What is the radiation resistance of antennas in lossy media?},
IEEE Antennas Propag.\ Mag.\ \textbf{62}, 75 (2020).
\href{https://doi.org/10.1109/MAP.2020.2976915}{doi:10.1109/MAP.2020.2976915}

\bibitem{Chance1978}
R.~R.~Chance, A.~Prock, and R.~Silbey,
\textit{Molecular fluorescence and energy transfer near interfaces},
in \textit{Advances in Chemical Physics} (Wiley, 1978), pp.~1--65.
\href{https://doi.org/10.1002/9780470142561.ch1}{doi:10.1002/9780470142561.ch1}

\bibitem{Ruppin1982}
R.~Ruppin,
\textit{Decay of an excited molecule near a small metal sphere},
J.\ Chem.\ Phys.\ \textbf{76}, 1681 (1982).
\href{https://doi.org/10.1063/1.443196}{doi:10.1063/1.443196}

\bibitem{BildstenCutler1992}
L.~Bildsten and C.~Cutler,
\textit{Tidal interactions of inspiraling compact binaries},
Astrophys.\ J.\ \textbf{400}, 175 (1992).
\href{https://doi.org/10.1086/171983}{doi:10.1086/171983}

\bibitem{PoissonSasaki1995}
E.~Poisson and M.~Sasaki,
\textit{Gravitational radiation from a particle in circular orbit around a black hole. V. Black-hole absorption and tail corrections},
Phys.\ Rev.\ D \textbf{51}, 5753 (1995).
\href{https://doi.org/10.1103/PhysRevD.51.5753}{doi:10.1103/PhysRevD.51.5753}

\bibitem{Dirac1938}
P.~A.~M.~Dirac,
\textit{Classical theory of radiating electrons},
Proc.\ R.\ Soc.\ Lond.\ A \textbf{167}, 148 (1938).
\href{https://doi.org/10.1098/rspa.1938.0124}{doi:10.1098/rspa.1938.0124}

\bibitem{WheelerFeynman1945}
J.~A.~Wheeler and R.~P.~Feynman,
\textit{Interaction with the absorber as the mechanism of radiation},
Rev.\ Mod.\ Phys.\ \textbf{17}, 157 (1945).
\href{https://doi.org/10.1103/RevModPhys.17.157}{doi:10.1103/RevModPhys.17.157}

\bibitem{Athanasiadis2002}
C.~Athanasiadis, P.~A.~Martin, A.~Spyropoulos, and I.~G.~Stratis,
\textit{Scattering relations for point sources: Acoustic and electromagnetic waves},
J.\ Math.\ Phys.\ \textbf{43}, 5683 (2002).
\href{https://doi.org/10.1063/1.1509089}{doi:10.1063/1.1509089}

\bibitem{Carney2004}
P.~S.~Carney, J.~C.~Schotland, and E.~Wolf,
\textit{Generalized optical theorem for reflection, transmission, and extinction of power for scalar fields},
Phys.\ Rev.\ E \textbf{70}, 036611 (2004).
\href{https://doi.org/10.1103/PhysRevE.70.036611}{doi:10.1103/PhysRevE.70.036611}

\bibitem{MTW1973}
C.~W.~Misner, K.~S.~Thorne, and J.~A.~Wheeler,
\textit{Gravitation}
(W.~H.~Freeman, San Francisco, 1973). ISBN 978-0-7167-0344-0.

\bibitem{Bishop2020}
N.~T.~Bishop, P.~J.~van der Walt, and M.~Naidoo,
\textit{Effect of a low density dust shell on the propagation of gravitational waves},
Gen.\ Relativ.\ Gravit.\ \textbf{52}, 92 (2020).
\href{https://doi.org/10.1007/s10714-020-02740-9}{doi:10.1007/s10714-020-02740-9}

\bibitem{ShibataKiuchi2017}
M.~Shibata and K.~Kiuchi,
\textit{Gravitational waves from remnant massive neutron stars of binary neutron star merger: Viscous hydrodynamics effects},
Phys.\ Rev.\ D \textbf{95}, 123003 (2017).
\href{https://doi.org/10.1103/PhysRevD.95.123003}{doi:10.1103/PhysRevD.95.123003}

\bibitem{BaymPatilPethick2017}
G.~Baym, S.~P.~Patil, and C.~J.~Pethick,
\textit{Damping of gravitational waves by matter},
Phys.\ Rev.\ D \textbf{96}, 084033 (2017).
\href{https://doi.org/10.1103/PhysRevD.96.084033}{doi:10.1103/PhysRevD.96.084033}

\bibitem{KocsisLoeb2008}
B.~Kocsis and A.~Loeb,
\textit{Brightening of an accretion disk due to viscous dissipation of gravitational waves during the coalescence of supermassive black holes},
Phys.\ Rev.\ Lett.\ \textbf{101}, 041101 (2008).
\href{https://doi.org/10.1103/PhysRevLett.101.041101}{doi:10.1103/PhysRevLett.101.041101}

\bibitem{Loeb2020}
A.~Loeb,
\textit{Upper limit on the dissipation of gravitational waves in gravitationally bound systems},
Astrophys.\ J.\ Lett.\ \textbf{890}, L16 (2020).
\href{https://doi.org/10.3847/2041-8213/ab72ab}{doi:10.3847/2041-8213/ab72ab}

\end{thebibliography}
\endgroup
\end{document}